\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.6cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Poincaré constants and low eigenvalues of central balls on manifolds with ends},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Poincaré inequality, manifolds with ends, variational eigenvalues, weighted star network}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Poincar\'e constants of central balls]{Poincar\'e constants and low eigenvalues of central balls on manifolds with ends}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\begin{document}
\begin{abstract}
We identify the same-ball Poincar\'e constants and every fixed variational eigenvalue of large central balls in manifolds with finitely many doubling Poincar\'e ends, and derive the corresponding oscillation formula for each $1<p<\infty$ under the model $p$-Poincar\'e hypothesis. The second-largest volume-resistance product need not bound the true quadratic constant: two unweighted three-dimensional parabolic ends satisfying relative annular connectivity give a counterexample with a factor of order $\log r/\log\log r$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}
Volume doubling and scale-invariant Poincar\'e inequalities are central hypotheses in the heat-kernel theory of complete manifolds; see the analytic equivalences in \cite[Theorem~2.3]{GIS}. A connected sum of manifolds satisfying these conditions provides a different setting: a function can be nearly constant on each large end region and change primarily near the compact core. Its mass is then governed by the end volumes, while the energy needed for such a change depends on the resistance between the core and the end. The corresponding central-ball Poincar\'e constant is the inverse of the first nonzero variational Neumann eigenvalue and measures the energetic cost of separating the ends. The connected-sum heat-kernel estimates of Grigor'yan and Saloff-Coste \cite{GSends} and Grigor'yan, Ishiwata and Saloff-Coste \cite{GISpar} developed the nonparabolic and parabolic theories, respectively, and provided the background for the central-ball Poincar\'e problem.

Grigor'yan, Ishiwata and Saloff-Coste \cite[Conjecture~2.16]{GIS} propose that the Poincar\'e constant of a large central ball on a manifold with nice ends is at most a constant multiple of the second-largest product $V_i(r)h_i(r)$, where $V_i$ is the model volume and $h_i$ its integrated reciprocal volume. Their Theorems~2.9 and 2.12 give estimates under nonparabolic or critical-order assumptions. We show that the conjectural bound fails without those assumptions, identify the replacement formula, and obtain estimates for all fixed indices of the same-ball variational spectrum. The resulting formula determines the asymptotic order of the same-ball constant. Unlike a ranking of individual volume--resistance products, it accounts for the mass available on the other side of each core-to-end contrast. This distinction also enters the higher fixed-index spectrum, for which the weighted star formed from the end masses and conductances gives a finite-dimensional variational description.

Let $M$ be a smooth complete connected weighted manifold with a compact core $K$ and $k\ge2$ ends $E_i$ weighted-isometric outside the core to corresponding exteriors of compact sets $K_i$ in complete connected noncompact weighted models $M_i$ of the same dimension. Fix $o\in K$ and $o_i\in K_i$. Let
\[
 V_i(r)=\mu_i(B_i(o_i,r)),\qquad h_i(r)=1+\int_1^r \frac{s}{V_i(s)}\,ds\quad (r\ge1).
\]
Assume that all models satisfy volume doubling and a scale-invariant quadratic Poincar\'e inequality, allowing integration of the gradient over a fixed enlargement of the ball. These model assumptions suffice for the quadratic estimates. For $B=B_M(o,r)$ let $\Lambda_2(B)$ be the optimal ratio
\[
 \sup_{v}\frac{\inf_c\int_B|v-c|^2\,d\mu}{\int_B|dv|^2\,d\mu}\]
over nonconstant $C^1(B)$ functions for which these integrals make sense. Both integrals in the Rayleigh quotient are taken over $B$. Let $\lambda_j(B)$ denote the infimum over $(j+1)$-dimensional subspaces of the supremum of the Rayleigh quotient $\int_B|dv|^2/\int_B|v|^2$, starting at $\lambda_0=0$, using finite mass and energy functions in the same class.
\begin{theorem}\label{thm:main}
For all sufficiently large $r$,
\begin{equation}\label{eq:poincare}
 \Lambda_2(B_M(o,r))\asymp
 \max_i h_i(r)\min\left\{V_i(r),\sum_{l\ne i}V_l(r)\right\}.
\end{equation}
At each radius put $m_i=V_i(r)$, $D_i=m_ih_i(r)$ and reorder so that $D_1\ge\cdots\ge D_k$. For $1\le j<k$, set $T_j=\sum_{i>j}m_i$ and $C_j=\sum_{i\le j}h_i(r)^{-1}$. Then
\begin{equation}\label{eq:spectrum}
 \lambda_j(B)^{-1}\asymp\max\{D_{j+1},\min(D_j,T_j/C_j)\}.
\end{equation}
For every fixed $j\ge k$, $\lambda_j(B)\asymp_j r^{-2}$.
\end{theorem}
\begin{theorem}\label{thm:p}
Fix $1<p<\infty$ and suppose instead that the models satisfy doubling and their scale-invariant $p$-Poincar\'e inequality. Put
\[
 H_i=1+\int_1^r(s/V_i(s))^{1/(p-1)}ds .
\]
With the power $p$ in both integrals in the oscillation ratio,
\[
 \Lambda_p(B_M(o,r))\asymp_p
 \max_i H_i^{p-1}\min\left\{V_i(r),\sum_{l\ne i}V_l(r)\right\}.
\]
\end{theorem}
\begin{theorem}\label{thm:counter}
There exists an unweighted complete three-dimensional two-ended manifold whose models are both parabolic, doubling, satisfy scale-invariant quadratic Poincar\'e inequalities and relative annular connectivity, such that on a sequence $r\to\infty$,
\[
 \frac{\Lambda_2(B_M(o,r))}{\min(V_1(r)h_1(r),V_2(r)h_2(r))}
 \asymp\frac{\log r}{\log\log r}\to\infty.
\]
\end{theorem}

Sections~\ref{sec:core}--\ref{sec:outer} establish the end oscillation and core-to-end resistance estimates. Section~\ref{sec:star} transfers the variational problem to a weighted star and proves the oscillation formula. Section~\ref{sec:var} computes the remaining fixed-index estimates, and Section~\ref{sec:counter} gives the unweighted counterexample.

\section{End averages and core-to-end energy}\label{sec:core}
Fix $1<p<\infty$ with the corresponding model $p$-Poincar\'e inequality, and write $E=\int_B|dv|^p\,d\mu$. Throughout, positive constants may depend on the fixed manifold and models, $k$, $p$, their doubling and Poincar\'e constants, and the fixed cutoffs; they do not depend on $r$. As the distance from a point of an exterior to its removed compact set is preserved by exterior isometry, the reference distances satisfy
\begin{equation}\label{eq:dist}
 |d_M(o,x)-d_i(o_i,x)|\le C_K\qquad (x\in E_i).
\end{equation}
The difference between distance to the reference point and distance to the compact set is bounded by a fixed compact-region diameter. Balls centered in an end and of radius smaller than the distance to the exterior boundary can be identified with model balls.

Choose fixed smooth cutoffs $\chi_i$, zero near $K_i$ and one outside a compact transition set. Let $\kappa\ge1$ be the common model enlargement factor. Fix $0<\rho<1/(16\kappa)$, $0<\eta<1/(100\kappa)$, and $t_0>1$ so large that every region $d_i(o_i,x)>t_0/2$ lies in the exterior where $\chi_i=1$. On a unit-speed ray $\xi_i$ from each model reference point, write $P_i(t)=B_i(\xi_i(t),\eta t)$. Choose a fixed connected relatively compact smooth domain $K_0$ containing $K$, all cutoff transition regions, and the exterior images of $P_i(t_0)$. Let $a_0$ be the mean of $v$ on $K_0$. The $p$-Poincar\'e inequality on $K_0$ gives $\int_{K_0}|v-a_0|^p\,d\mu\le CE$ for large $r$. Define $v_i=a_0+\chi_i(v-a_0)$ on the model $B_i(o_i,r/2)$, with $\chi_i$ a fixed cutoff zero near $K_i$, one beyond the fixed transition, and fill the removed part by $a_0$. Formula \eqref{eq:dist} guarantees that values of $v$ needed for this extension lie in $B$ for large $r$. The product rule and the core estimate imply $\int_{B_i(o_i,r/2)}|dv_i|^p\le CE$.

Put $R=\rho r>t_0$ and let $a_i$ be the mean of $v_i$ on $P_i(R)$. By doubling its measure is comparable to $V_i(R)\asymp V_i(r)=m_i$.
\begin{lemma}[End averages]\label{lem:end-average}
For each end,
\begin{align}
 \int_{B_M(o,R)\cap E_i}|v-a_i|^p\,d\mu&\le Cr^p E,\label{eq:inner}\\
 |a_i-a_0|^p&\le C H_i^{p-1}E.\label{eq:coremean}
\end{align}
\end{lemma}
\begin{proof} The $p$-Poincar\'e estimate on $B_i(o_i,2R)$ uses only energy inside $B_i(o_i,r/2)$. Replacing its mean by the average on $P(R)$ by Jensen and relative volume comparison, then undoing the extension in the fixed core region, gives \eqref{eq:inner}.
Here for large $r$ the model part of the integration domain is contained in $B_i(o_i,2R)$ by \eqref{eq:dist}.

For $t_0\le t\le u\le2t$, $u\le R$, join the ray centers by $O_\eta(1)$ balls with comparable radii $\eta t$ and consecutive center spacing at most $\eta t/2$. Every pair fits in a containing ball of radius $4\eta t$. Since $4\kappa\eta<1/2$ and $3R<r/2$, its $\kappa$-enlargement lies in $t/2<d_i(o_i,x)<3t$ and inside $B_i(o_i,r/2)$; the choice of $t_0$ places it in the exterior where $\chi_i=1$. Jensen and Poincar\'e on that containing ball, with volume comparable to $V_i(t)$, give the bound
\[
 C\frac{t}{V_i(t)^{1/p}}
 \left(\int_{t/2<d_i<3t}|dv_i|^p d\mu_i\right)^{1/p}
\]
for the difference of means on $P_i(t)$ and $P_i(u)$. The fixed initial mean over $P_i(t_0)$ differs from $a_0$ by at most $CE^{1/p}$, by Jensen and the estimate on $K_0$. Double $t$ successively up to $R$ and include the last partial interval. The annuli have bounded overlap and H\"older's inequality for the sum of weights gives \eqref{eq:coremean}.
Indeed, the conjugate powers of the weights are $(t^p/V_i(t))^{1/(p-1)}$, whose dyadic sum is comparable to the integral in $H_i$ by doubling on each radial interval. \end{proof}
For use below, note that $m_i H_i^{p-1}\ge c r^p$ by the contribution on $[r/2,r]$, and $H_i^{p-1}\le Cr^p$ by $V_i(s)\ge V_i(1)$ for $s\ge1$.

\section{Same-ball estimate in the outer region}\label{sec:outer}
\begin{proposition}[Outer oscillation]\label{prop:outer}
For each $i$,
\begin{equation}\label{eq:outer}
 \int_{B\cap E_i}|v-a_i|^p\,d\mu\le Cr^p E.
\end{equation}
\end{proposition}
\begin{proof} Let $x\in E_i$ with $R\le d=d_M(o,x)<r$. On a minimizing geodesic towards $o$, travel length $L=d-R/2$; denote by $y(s)$ the point a distance $s$ from $x$. The segment remains at distance at least $R/2$ from $o$, and hence at least $R/3$ from $K$ for sufficiently large $r$. It stays in end $i$. Put $s_j=2^{-j}L$, $\ell_j=2^{-j}r$, so that $\rho\ell_j/2\le s_j\le\ell_j$. Write $b_j$ for the mean on $B_M(y(s_j),\delta s_j)$ with fixed $0<\delta<\rho/(100\kappa)$. The first ball lies in $B_M(o,R)$ and its mass is comparable to $m_i$ by the fixed scale and the comparison of centers. Formula \eqref{eq:inner} gives $|b_0-a_i|\le Cr(E/m_i)^{1/p}$.

Between $s_j/2$ and $s_j$ choose centers at spacings at most $\delta s_j/4$, with ball radii $\delta s$ there. Every adjacent pair lies in a ball of radius $4\delta s_j$ whose $\kappa$ enlargement stays within the original ball and within the exterior: the distance of each center to the boundary of $B$ is at least its distance traveled from $x$, and its distance to the core is at least $R/3$. Thus these Poincar\'e estimates only use $E$. The masses of the balls are comparable to $\mu_i(B_i(x,\ell_j))$ by doubling, since distances to $x$ are $O(\ell_j)$ and radii are bounded positive multiples of $\ell_j$. Extend $g=1_{B\cap E_i}|dv|^p$ by zero to the rest of the model. The mean comparison as in the previous section gives
\begin{equation}\label{eq:step}
 |b_{j+1}-b_j|\le C\ell_j
 \left(\frac{\int_{B_i(x,2\ell_j)}g\,d\mu_i}{\mu_i(B_i(x,\ell_j))}\right)^{1/p}.
\end{equation}
Indeed, every integration ball is contained in this model ball by the exterior identification and the length bound on the path; the larger model ball is used only after extension by zero. Since $v$ is continuous on the open ball, $b_j\to v(x)$. The right side of \eqref{eq:step} is a measurable function of $x$, expressed in terms of model balls centered at $x$.

For every $j$, Fubini and model doubling give
\[
 \int_{B\cap E_i}\frac{\int_{B_i(x,2\ell_j)}g(y)\,d\mu_i(y)}
              {\mu_i(B_i(x,\ell_j))}\,d\mu_i(x)
 \le C\int g(y)\,d\mu_i(y)\le CE .
\]
Indeed, $d_i(x,y)<2\ell_j$ implies comparable denominators at $x,y$, and the $x$-integration is restricted to $B_i(y,2\ell_j)$. The volume of $B\cap E_i$ is at most $Cm_i$. Taking $L^p$ norms of the telescope, using Minkowski and $\sum_j\ell_j=2r$, yields \eqref{eq:outer}, together with \eqref{eq:inner}.
\end{proof}

\section{Comparison with a weighted star}\label{sec:star}
Consider a star with zero mass at its common vertex and masses $m_i$ at the leaves. Define on leaf values $a=(a_i)$
\[
 Q_p(a)=\min_z\sum_i H_i^{1-p}|a_i-z|^p,\qquad
 M_p(a)=\sum_i m_i|a_i|^p .
\]
Let $J_p=\sup_{a\not\equiv\mathrm{const}}\inf_c M_p(a-c\mathbf1)/Q_p(a)$.
\begin{lemma}[Comparison of oscillation constants]\label{lem:star-comparison}
The average map $P:v\mapsto(a_i)$ preserves constants and satisfies
\begin{equation}\label{eq:trace}
 Q_p(Pv)\le CE,\qquad
 \int_B|v|^p\,d\mu\le C(M_p(Pv)+r^p E).
\end{equation}
For every leaf vector $a$ there is a Lipschitz extension $Sa$ with
\begin{equation}\label{eq:ext}
 \int_B|dSa|^p\,d\mu\le C Q_p(a),\qquad
 \int_B|Sa-c|^p\,d\mu\ge c_0 M_p(a-c\mathbf1)\quad\text{for every }c.
\end{equation}
For $p=2$ this extension is linear in $a$. In particular,
\[
 J_p\lesssim\Lambda_p(B)\lesssim J_p+r^p.
\]
\end{lemma}
\begin{proof}
By \eqref{eq:coremean} with $z=a_0$ and \eqref{eq:outer}, we obtain \eqref{eq:trace}.
In this last inequality, the compact core mass is at most $C(|a_0|^p+E)$. By \eqref{eq:coremean}, $|a_0|^p\le C(|a_i|^p+H_i^{p-1}E)$, and $H_i^{p-1}\le Cr^p$, $m_i\ge c>0$, so the core term is covered.

Conversely, choose a scalar $z$ attaining the minimum in $Q_p(a)$ and construct a compact-region extension $Sa$. Give it the value $z$ at the core and on each model inside a fixed $t_0$. On intervals $[t_l,2t_l]$ with $t_l=2^lt_0$ and $2t_l\le r/8$, change the value linearly in model distance by
\[
 (a_i-z)w_l/W_i,\qquad
 w_l=(t_l^p/V_i(t_l))^{1/(p-1)},\qquad W_i=\sum_l w_l .
\]
After the last interval take the value $a_i$. By doubling the denominator $W_i$ is comparable to $H_i$, including the bounded initial term and the omitted final fixed-ratio radial range. Each interval has gradient at most $|a_i-z|w_l/(W_i t_l)$ and volume at most $CV_i(t_l)$, so its energy is at most
\[
 C|a_i-z|^p W_i^{-p}w_l^p V_i(t_l)t_l^{-p}
 = C|a_i-z|^p W_i^{-p}w_l.
\]
Summing over intervals and ends yields the energy bound in \eqref{eq:ext}.
For the mass bound, each ray ball centered at radius $r/2$ with radius $r/16$ is in the constant plateau, lies entirely in $B$ by \eqref{eq:dist}, and has mass comparable to $m_i$ by doubling. These balls are disjoint across ends. The radial extension is Lipschitz and defined in a neighborhood of the closed ball. On this compact neighborhood, smooth approximation in $W^{1,p}$ by coordinate convolutions and a partition of unity shows the oscillation estimates apply to the $C^1(B)$ test class. For the quadratic extension the minimizer $z$ is linear in $a$, and one may approximate its finitely many basis extensions simultaneously in $W^{1,2}$: the Gram mass matrices converge and are positive definite by \eqref{eq:ext}, so the resulting subspaces have the required dimension and their Rayleigh suprema converge.

Applying \eqref{eq:trace} to $v-c$ and \eqref{eq:ext} in the opposite direction proves the comparison of oscillation constants.
\end{proof}

\begin{lemma}[Star oscillation]\label{lem:star-osc}
For $J=\max_i H_i^{p-1}\min(m_i,\sum_{l\ne i}m_l)$,
\[
 2^{-p}J\le J_p\le2^{p-1}J.
\]
\end{lemma}
\begin{proof} For a fixed leaf $i$, take $a_i=1$ and all other $a_l=0$, and choose $z=0$ in $Q_p$, giving denominator at most $H_i^{1-p}$. If $|c|\ge1/2$ the other leaves contribute at least $2^{-p}\sum_{l\ne i}m_l$; otherwise $|1-c|\ge1/2$ and leaf $i$ contributes at least $2^{-p}m_i$. Hence $J_p\ge2^{-p}J$.

If every mass is at most half the total, choose $c=z$, the minimizer of $Q_p$, in the oscillation numerator. Then $m_iH_i^{p-1}\le J$ for every $i$, so the numerator is at most $JQ_p(a)$. If a heavy leaf $s$ has $m_s>\sum_{i\ne s}m_i$, choose $c=a_s$. The triangle inequality in power $p$ gives
\[
 \sum_{i\ne s}m_i|a_i-a_s|^p
 \le 2^{p-1}\left(\sum_{i\ne s}m_i|a_i-z|^p
       +\big(\sum_{i\ne s}m_i\big)|a_s-z|^p\right).
\]
Every coefficient here times its corresponding $H_i^{p-1}$ is at most $J$. Therefore $J_p\le 2^{p-1}J$.\end{proof}

At least one leaf has mass at most half, so $J\ge c r^p$ by the lower estimate for $m_iH_i^{p-1}$. Absorb the additive $r^p$ and obtain Theorem~\ref{thm:p}; its $p=2$ case gives \eqref{eq:poincare}.

\section{The complete fixed-index variational estimates}\label{sec:var}
For $p=2$, put $H_i=h_i$ and denote the increasing variational values of $Q_2/M_2$ by $0=\nu_0<\nu_1\le\cdots\le\nu_{k-1}$. Since $m_ih_i\ge cr^2$, choosing $z=0$ in $Q_2$ gives $Q_2(a)\le Cr^{-2}M_2(a)$ and all positive $\nu_j\le Cr^{-2}$. We compare with the ball. The linear extension \eqref{eq:ext} gives $\lambda_j(B)\le C\nu_j$ for $j<k$, by taking the first $j+1$ star eigendirections and their smooth approximations. For the reverse direction, let a $(j+1)$-dimensional subspace on the ball have Rayleigh supremum $q$. If $C r^2q\ge1/2$ (using $C$ from the mass bound in \eqref{eq:trace}), the desired $q\ge c\nu_j$ follows from the preceding star upper bound. Otherwise the mass bound implies $M_2(Pv)\ge c\|v\|_{L^2(B)}^2$ on the whole subspace. Thus $P$ is injective there and $Q_2(Pv)/M_2(Pv)\le Cq$ by \eqref{eq:trace}, giving $\nu_j\le Cq$ by the variational principle. Taking the infimum gives $\lambda_j(B)\asymp\nu_j$.

\begin{proposition}[Inverse star eigenvalues]\label{prop:star-spectrum}
For $1\le j<k$, put
\[
 W_j=\max\{D_{j+1},\min(D_j,T_j/C_j)\}.
\]
Then
\[
 \tfrac12 W_j\le\nu_j^{-1}\le2W_j,
\]
and the factors are sharp for the weighted star.
\end{proposition}
\begin{proof} Let $\mathbf{u}=(\sqrt{m_i})_{i=1}^k$, $P_0$ be the orthogonal projection onto $\mathbf{u}^\perp$, and $\mathcal{D}=\operatorname{diag}(D_i)$. Changing variable $x_i=\sqrt{m_i}a_i$ turns $M_2$ into $|x|^2$, and minimizing over the constant coordinate turns $Q_2$ into the matrix
\[
 L_*=\mathcal{D}^{-1}-\mathcal{D}^{-1}\mathbf{u}(\mathbf{u}^*\mathcal{D}^{-1}\mathbf{u})^{-1}\mathbf{u}^*\mathcal{D}^{-1}.
\]
It annihilates $\mathbf{u}$. For $x\in \mathbf{u}^\perp$, direct multiplication gives $L_*P_0\mathcal{D}P_0x=x$, since $L_*P_0=L_*$ and $L_*\mathcal{D}x=x-\mathcal{D}^{-1}\mathbf{u}(\mathbf{u}^*\mathcal{D}^{-1}\mathbf{u})^{-1}\mathbf{u}^*x=x$. Thus $\nu_j^{-1}$ is the $j$th largest eigenvalue $\mu_j$ of $P_0\mathcal{D}P_0$ on $\mathbf{u}^\perp$.

Let $\mathcal{D}^{(j)}$ be $\mathcal{D}$ with coordinates beyond $j$ replaced by zero. The $j$ positive eigenvalues of $P_0\mathcal{D}^{(j)}P_0$ equal the eigenvalues of
\[
 G=\mathcal{D}_I^{1/2}\left(I_j-\frac{\mathbf{u}_I\mathbf{u}_I^*}{\|\mathbf{u}\|^2}\right)\mathcal{D}_I^{1/2},
 \qquad I=\{1,\ldots,j\},
\]
by exchanging a rectangular matrix and its adjoint in their two products. Since $T_j=\sum_{i>j}m_i>0$, the inner factor is invertible. The rank-one inverse formula, verified by multiplication, gives
\[
 G^{-1}=\mathcal{D}_I^{-1}
      +\frac{(\mathcal{D}_I^{-1/2}\mathbf{u}_I)(\mathcal{D}_I^{-1/2}\mathbf{u}_I)^*}{T_j}.
\]
The two positive matrices have norms $D_j^{-1}$ and $C_j/T_j$. The norm of their sum lies between their maximum and their sum. Hence the least eigenvalue $b_j$ of $G$ satisfies
\[
 \tfrac12\min(D_j,T_j/C_j)\le b_j\le\min(D_j,T_j/C_j).
\]
The omitted compression $P_0(\mathcal{D}-\mathcal{D}^{(j)})P_0$ is positive and has norm at most $D_{j+1}$, giving $b_j\le\mu_j\le b_j+D_{j+1}$ by min--max. Also the span of the first $j+1$ coordinate vectors intersects $\mathbf{u}^\perp$ in dimension at least $j$; on that intersection the Rayleigh quotient of $P_0\mathcal{D}P_0$ is at least $D_{j+1}$. Therefore $\mu_j\ge D_{j+1}$. Combining these bounds,
\[
 \tfrac12 W_j\le\nu_j^{-1}\le2W_j,\qquad
 W_j=\max\{D_{j+1},\min(D_j,T_j/C_j)\}.
\]
For the star alone both factors are sharp: with $k=2$, direct compression gives $\mu_1=(m_2D_1+m_1D_2)/(m_1+m_2)$. Take $D_1=N,D_2=1$ and $m_1=m_2=1$ to approach the lower factor; take $m_1=N,m_2=1$ to approach the upper factor. \end{proof}

Combining Proposition~\ref{prop:star-spectrum} with the preceding variational comparison proves \eqref{eq:spectrum}.

Finally in any $(k+1)$-dimensional trial subspace of ball functions there is a nonzero vector in $\ker P$; the mass bound in \eqref{eq:trace} then gives Rayleigh quotient at least $cr^{-2}$. Hence $\lambda_k\ge cr^{-2}$, and all larger indices have this lower bound by monotonicity. For each fixed $j\ge k$, choose $j+1$ disjoint balls centered at evenly spaced points on one model ray between radii $r/3$ and $2r/3$, each of radius $r/(20(j+1))$. They lie in $B$ for large $r$. On each choose a Lipschitz cutoff one on its half-radius ball and descending to zero at its boundary. Its energy-to-mass quotient is bounded by $C_jr^{-2}$ by doubling and its gradient bound. Disjoint support gives the same estimate on their span, and smooth approximations give admissible subspaces as above. This establishes the remaining estimates in Theorem~\ref{thm:main}.

\section{A two-ended unweighted counterexample}\label{sec:counter}
\subsection{Construction and geometric hypotheses}
Choose a smooth $2\pi$-periodic function $0\le\psi\le1$, equal to one within distance $1/4$ of $2\pi\mathbb Z$, and zero within distance $1/4$ of $\pi+2\pi\mathbb Z$. Each model is the smooth product $\mathbb R^2\times\mathbb S^1$ with metric
\[
 dx_1^2+dx_2^2+w_i(s)^2d\theta^2,\qquad
 s=|x|,\quad \theta\in\mathbb R/(2\pi\mathbb Z).
\]
For large $s$ put $u=\log s$ and prescribe
\[
 w_1(s)=u^{\psi(\log u)},\qquad w_2(s)=u.
\]
Extend each positively and smoothly to all $s\ge0$, equal to one near zero and with $w_i\ge1$. The measure is the unweighted Riemannian volume $w_i(|x|)dx\,d\theta$. Projection onto the plane is 1-Lipschitz; because $w_i\ge1$, the metric dominates the standard product metric, and local smooth comparability yields completeness. The models are connected and noncompact. We verify volume doubling, the scale-invariant quadratic Poincar\'e inequality and relative annular connectivity for both models.

For either $w$, $w(s)\le C(1+\log(2+s))$ and $|d\log w/d\log s|\to0$: for $w_1$ the derivative is
\[
 \frac{\psi'(\log\log s)\log\log s+\psi(\log\log s)}{\log s},
\]
and for $w_2$ it is $1/\log s$. Integrating a bound of $1/2$ on its absolute value for sufficiently large $s$, and absorbing the fixed initial range into the constant, gives for $0<t\le s$
\begin{equation}\label{eq:wratio}
 C^{-1}(t/s)^{1/2}\le w(t)/w(s)\le C(s/t)^{1/2}.
\end{equation}
In particular
$\int_0^s t w(t)dt\asymp s^2 w(s)$, by the upper bound integrated over $[0,s]$ and lower bound on $[s/2,s]$.

First consider the plane with weighted measure $w(|x|)dx$. For a disk whose center is at distance at least twice its radius from zero, the weight is comparable throughout it by \eqref{eq:wratio}. A disk with center at distance less than twice its radius $S$ has weighted measure comparable to $S^2w(S)$: enclose it in the centered disk of radius $3S$ for the upper bound and take a fixed proportion subdisk at radius comparable to $S$ for the lower. These observations give doubling for all disks (including those whose doubled disk is near zero). For Poincar\'e on centered disks, separate angular fluctuations from the circle mean $F(t)$. The circular Poincar\'e inequality bounds the angular component by $S^2$ times its angular gradient energy. For the radial component, Cauchy--Schwarz on $[t,S]$ gives
\begin{align*}
 \int_0^S|F(t)-F(S)|^2t w(t)dt
 &\le \int_0^S |F'(t)|^2t w(t)dt
       \int_0^S\frac{\int_0^\tau t w(t)\,dt}{\tau w(\tau)}\,d\tau\\
 &\le C S^2\int_0^S|F'(t)|^2t w(t)dt .
\end{align*}
The second line uses the preceding centered volume estimate, and Jensen bounds $F'$ by the full radial derivative. Take the optimal constant no worse than $F(S)$. Off-center disks far from zero use the usual planar Poincar\'e with comparable weight. Those near zero are contained in a centered disk of radius $3S$ lying inside the fivefold enlargement of the original disk. The centered estimate with its optimal constant now bounds their oscillation by $CS^2$ times energy in the enlargement. This proves the scale-invariant quadratic inequality on the weighted plane.

We transfer these estimates to the actual three-dimensional metric. For a ball centered at $(x,\theta)$ of radius $t$ with $|x|\ge4t$, \eqref{eq:wratio} makes the fiber length parameter $w$ comparable to $w(|x|)$ on the plane disk of radius $2t$. The ball is enclosed in a product of a planar disk of radius $t$ with the circle arc of angular half-width $\min(\pi,Ct/w(|x|))$. Indeed, a path of length $t$ projects into that disk and its angular displacement is bounded by its length divided by the minimum fiber length parameter there. Conversely a product with planar radius $ct$ and angular half-width $\min(\pi,ct/w(|x|))$ lies in the ball by first moving along the fiber at $x$ and then translating in the plane. The outer product lies in a fixed multiple of the original ball by the same explicit path. Both product volumes are comparable to
\[
 t^2\min(w(|x|),t),
\]
using the uniform weight comparison. This proves doubling for such balls and their doubles when $|x|\ge8t$. If $4t\le |x|<8t$ the next near-center estimates for doubled balls give the comparison instead. On the outer product, decompose oscillation into fiber and plane variables using their product averages (the density is independent of angle). The plane disk inequality with comparable weight costs $Ct^2$, and the fiber arc inequality costs $C w(|x|)^2$ times the square of its angular width, at most $Ct^2$. When the arc is the whole circle use its periodic Poincar\'e inequality, also whose circumference is $O(t)$. The actual angular energy has coefficient $w^{-2}$, comparable on the product. The resulting product estimate bounds the oscillation on the original ball using energy in a fixed enlargement.

If $|x|<8t$ and $t$ is sufficiently large, the ball contains the product of the planar disk centered at $x$ of radius $t/2$ with the full circle: rotate at the starting point at cost at most $\pi w(|x|)=o(t)$, then translate. It is contained in the planar radius-$t$ disk times the full circle by projection. The plane volume estimate above (and weight comparison for centers between $2t$ and $8t$) gives comparable volumes $t^2w(t)$ for these products. Thus doubling holds, including intermediate center-to-radius ratios. For a function on the outer product decompose into fiber oscillation and fiber mean. The fiber Poincar\'e bound costs $C\sup_{s\le9t}w(s)^2\le Ct^2$. Jensen bounds the weighted plane energy of the fiber mean by the original horizontal energy, and the weighted-plane inequality bounds its oscillation by $Ct^2$ times that energy on a fixed enlarged planar disk. The entire expanded disk times the circle lies in a fixed enlargement of the original metric ball by the same rotation-plus-translation argument. The remaining radii and centers not covered by these cases are bounded; smooth positive uniform metric comparison to a product on a compact region yields the same local ball volume and enlarged Poincar\'e inequalities (and for very small radii one may use uniformly controlled smooth charts). This verifies the model assumptions at all scales, and in particular at the origin-fiber basepoint $V_i(r)\asymp r^2w_i(r)$ for large $r$.

The models are parabolic since the integral $\int_1^\infty s/V_i(s)ds$ diverges, using $w_i(s)\le\log s$ at large radii. Equivalently, the radial trial functions as in \eqref{eq:ext} have energy tending to zero while identically one in an arbitrary fixed core, which is the zero-capacity criterion for parabolicity. To verify relative annular connectivity, distance of $(x,\theta)$ to the origin-fiber reference point lies between $s=|x|$ and $s+\pi$, by first rotating at the origin where $w(0)=1$. Thus the metric sphere of radius $r$ lies in the connected product annulus $r-\pi\le s\le r$, all of which is contained in the metric distance interval $[r-\pi,r+\pi]$. For sufficiently large radii this lies in $[r/2,2r]$ and yields the required relative annular connectivity. Cut out small compact balls at the reference points and glue the boundaries by a smooth compact neck. The resulting complete unweighted smooth manifold has the two indicated models outside a compact region.

\subsection{Asymptotic separation of the resistances}
Put $T=e^{2\pi l}$ and $r=\exp T$ for integers $l\to\infty$. Both $w_i(r)=T$, so $m_1\asymp m_2\asymp r^2 T$. Choose $s_0\ge e$ so that the volume comparisons $V_i(s)\asymp s^2w_i(s)$ and the prescribed formulas for $w_i$ hold for $s\ge s_0$. The integral over $[1,s_0]$ is bounded; substituting $u=\log s$ on $[s_0,r]$ gives
\[
 h_i(r)\asymp 1+\int_{\log s_0}^{T}\frac{du}{w_i(e^u)}.
\]
For $i=2$, this is $1+\int_{\log s_0}^T u^{-1}\,du\asymp\log T$. For $i=1$, take $l$ large enough that $e^{-\pi-1/4}T\ge\log s_0$. Then the interval $[e^{-\pi-1/4}T,e^{-\pi+1/4}T]$ lies inside $[\log s_0,T]$; its logarithm lies within distance $1/4$ of $2\pi l-\pi$, so $\psi(\log u)=0$ there by periodicity. Thus $w_1(e^u)=1$ on an interval of length $(e^{-\pi+1/4}-e^{-\pi-1/4})T$, giving $h_1(r)\ge cT$. The upper bound $h_1(r)\le CT$ follows from $w_1\ge1$. Formula \eqref{eq:poincare} now gives
\[
 \Lambda_2(B)\asymp r^2T^2,\qquad
 \min(V_1h_1,V_2h_2)\asymp r^2T\log T.
\]
Their ratio is comparable to $T/\log T=\log r/\log\log r$, proving Theorem~\ref{thm:counter}. The lower bound on $\Lambda_2(B)$ also follows by testing the oscillation quotient with the radial extension in \eqref{eq:ext} for leaf values $(1,0)$.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and OpenAI Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}